\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{graphicx,booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Detecting and Estimating a Spike by Adaptive Matrix Products},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\spikehead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\spikehead{Detecting and Estimating a Spike by Adaptive Matrix Products\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\spikehead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}

\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}
\allowdisplaybreaks[1]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Detecting and Estimating a Spike\\[4pt] by Adaptive Matrix Products\par}
\vspace{10pt}
{\large Joshua Nunley\par}
\end{center}
\vspace{3pt}
\begingroup\small\noindent
{\sffamily\bfseries\color{teal}Abstract}\enspace
How many matrix products does it take to detect a rank-one signal, and how many more to estimate its direction? For a Gaussian orthogonal ensemble of dimension $d$ with a fixed spike $\lambda>1$, the two transitions occur at $\frac14\log_\lambda d$ and $\frac12\log_\lambda d$. We determine the optimal testing power and the optimal probability of exceeding each attainable overlap threshold throughout the bounded transition windows. The bounds allow arbitrary adaptive queries, randomization and unlimited computation. A single Krylov sequence attains both laws. At the testing transition, a noisy observation of a squared normal suffices to simulate any transcript under the two marginal laws. If the strength is unknown in a compact interval above one, a single sequential test with a common false alarm budget incurs an additional delay of $\log\log\log d/(4\log\lambda)$ products. We give the minimax power curve at this delay.
\par\endgroup
\medskip
\section{What can a sequence of products reveal?}

Suppose the first few products with a large symmetric matrix look like pure noise. Is it worth continuing with the same starting vector? If the matrix hides a signal, a poor start can cost several additional products. One might instead try many starts, then choose where to invest the remaining budget. We show that at the transition where this choice would matter, every adaptive method faces the same random initial amplitude as a single run.

Consider
\begin{equation}\label{eq:model}
          Y=W+\lambda vv^\top,\qquad v\in\R^d,\qquad \|v\|=1 .
\end{equation}
The upper triangular entries of $W$ are independent centered normals of variance $1/d$ off the diagonal and $2/d$ on it. One query with any vector $x$ returns $Yx$ exactly. The algorithm can choose its next query, stop and produce an output using arbitrary measurable functions of its history and independent random coins. We take histories and randomness on standard Borel spaces. It has no other access to the matrix. Time zero precedes all queries. We count products, with no charge for storage or other computation.

The null has $\lambda=0$. In the alternative let $\lambda>1$ be fixed and known for now. Under the prior, $v$ is uniform on the sphere and independent of $W$. The worst-case version takes the infimum over unit $v$ of each performance measure. Averaging is an upper bound on this infimum. Precomposing any procedure with a random orthogonal change of coordinates and undoing it on output gives the average performance for every $v$. This preserves the null and needs no extra product. We can therefore work under the prior.

Write $G,N$ for independent standard normals, $\Phi$ for their distribution function, and put
\[
   a=\lambda^2,\qquad R=1-\lambda^{-2},\qquad
   b_t=\frac{a^t}{\sqrt{2dR^3}},\qquad B_t=\frac{a^t}{d}.
\]
The distinction between $b_t$ and $B_t$ gives two different time scales. All logarithms without a base are natural.

\begin{theorem}[Detection]\label{th:test}
With a hard cap of $T=T_d$ products and null rejection probability at most $\alpha\in(0,1)$, the largest power is
\begin{equation}\label{eq:power}
           \E\Phi\big(\Phi^{-1}(\alpha)+b_T G^2\big)+o(1).
\end{equation}
If $b_T=O(1)$, every transcript can be simulated, up to $o(1)$ in total variation under both hypotheses, from the single observation
\begin{equation}\label{eq:binary}
                 N\qquad\text{versus}\qquad N+b_T G^2.
\end{equation}
The simulator is the same under the two hypotheses and does not see $G$. Conversely one sequence of products yields this observation up to the same type of error.
\end{theorem}

The simulation concerns the two marginal transcript laws, with the alternative averaged over $v$. It gives no reconstruction jointly with a specified hidden direction.

\begin{theorem}[Estimation]\label{th:estimate}
Let $q$ be any unit vector returned within $T$ products. For each fixed $0<\eta<R$, the largest probability that $|q^\top v|^2>\eta$ is
\begin{equation}\label{eq:overlap}
    \PP\{W_T>\eta\}+o(1),\qquad
      W_T= R\,\frac{B_T G^2}{R^3+B_T G^2}.
\end{equation}
The optimal mean squared overlap is $\E W_T+o(1)$. For the leading eigenline of $Y$, the corresponding assertions hold with $W_T/R$ and thresholds in $(0,1)$.
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=.99\linewidth]{power.pdf}
\caption{One sequence of products at $\lambda=\sqrt2$. Curves give limiting testing power at level $0.05$ and probability of squared overlap above $1/4$ at each budget. Circles use 30,000 simulated histories per hypothesis, the test in~\eqref{eq:guard} and the polynomial in~\eqref{eq:filter}. Crosses show power with only the final score when the difference exceeds two percentage points. Section~\ref{sec:empirical} gives the protocol.}
\label{fig:power}
\end{figure}

Both answers are attained using the same queries. Start at a uniform unit vector $x_0$. At date $j$ query $x_{j-1}$, remove from the reply its projection on $x_0,\ldots,x_{j-1}$ and normalize what remains to obtain $x_j$. This is the Lanczos construction in exact arithmetic. Theorems~\ref{th:test} and~\ref{th:estimate} keep the effects of integer rounding. An additional product multiplies $b_T$ and $B_T$ by $a$. For example, when $\lambda=\sqrt2$, increasing $d$ from $2^{12}$ to $2^{24}$ delays the testing curve by three products and the estimation curve by six, as in Figure~\ref{fig:power}.

\subsection{A common false alarm budget}

Now fix $1<\lambda_-<\lambda_+<\infty$ and write $I=[\lambda_-,\lambda_+]$. A sequential test uses the same rule at every strength in $I$. It may raise one alarm at a stopping time $\sigma$, including at time zero, with $\sigma=\infty$ for no alarm. Its null constraint is $\PP_0(\sigma<\infty)\le\alpha$. For $s>0$ define
\begin{equation}\label{eq:date}
  u_d=\sqrt{2\log\log d},\qquad
  t_s(\lambda)=\min\{t\ge 0\text{ integer}: b_t(\lambda)\ge s u_d\}.
\end{equation}
The deadline is used for evaluation. It is hidden from the procedure.

\begin{theorem}[Unknown strength]\label{th:unknown}
For every fixed $s>0$,
\begin{equation}\label{eq:unknown}
 \lim_{d\to\infty}\ \sup_{\sigma}\ \inf_{\lambda\in I}
           \PP_\lambda\{\sigma\le t_s(\lambda)\}
       =\alpha+(1-\alpha)\PP\{sG^2>1\},
\end{equation}
where the supremum is over the sequential tests above, including their choice of adaptive queries. One test based on the successive residuals works for every fixed $s$.
\end{theorem}

Taking logarithms in~\eqref{eq:date} gives, uniformly on $I$,
\[
 t_s(\lambda)=\frac{\log d}{4\log\lambda}
            +\frac{\log\log\log d}{4\log\lambda}+O_{I,s}(1).
\]
Consequently subtracting a uniformly diverging number of products from these deadlines (down to zero) leaves minimax power $\alpha$, and adding such a number gives power tending to one. Indeed compare with a smaller or larger fixed $s$ before taking its limit. The requirement of a single rule across the interval is essential. The worst-case limit uses strengths at which the integer deadline is exact.

\subsection{Connections and proof strategy}

\citet[Theorem 2.3]{strict} gave a logarithmic adaptive testing obstruction. Their later paper \citep{sea} obtains gap-dependent adaptive PCA lower bounds from a deformed Wigner model. Here we identify the binary experiment itself at the transition, and use it at several earlier stopping dates for one test of unknown strength. A related use of Lanczos in sample covariance models estimates the number of spikes \citep{adts}. The question with all entries observed is different \citep{detection,pca}. General first-order methods can also be compared through orthogonalization at fixed iteration counts \citep{cmw,gfom}. We track an initially microscopic correlation through a growing number of queries.

A close precedent for estimation is \citet[Theorem 1 and Remark 1]{zhang}. For deterministic polynomials on an independent Gaussian start, that work gives the critical degree and the limiting optimal mean squared overlap with the leading eigenvector. We use the polynomial of its equation (24). The new upper bound permits all adaptive product algorithms and controls every fixed interior success threshold. The full-data outlier and overlap limits used in the comparison are classical \citep[Theorems 2.1--2.2]{bgn}.

The common step in our proofs is to expose the hidden correlations at a time when the observable history still has nearly its null law. Only one principal variance can be large on the scale of the largest possible amplification. For testing, the squared lengths of the subsequent observable shifts telescope, even if the procedure changes its query at every step. For estimation the useful quantity is instead the ratio of captured to remaining squared projection. Its nonlinear recursion determines the final loss.
\section{The information in a new column}\label{sec:experiment}

Fix a compact interval $I\subset(1,\infty)$ throughout the proofs. Error estimates up to and including Section~\ref{sec:seq} are uniform over $\lambda\in I$ and over procedures. We use at most $C\log d$ queries there, with $C$ fixed. An algorithm may be padded after stopping. A query in the span of previous ones has a known answer, so we can always use a fresh orthogonal unit query instead, storing its reply for later. For any other query, subtract the known part and normalize, then reconstruct the requested answer. Orthogonalization and padding can be done date by date and preserve all original stopping events.

After $j$ products let $U_j$ be the query space and $S_j=U_j+YU_j$ the space of all queries and replies. Use observable orthonormal frames, completing bases measurably, for example by scanning the coordinate vectors. With $P$ denoting orthogonal projection, put
\[
 p_j=\|P_{S_j}v\|^2,\quad r_j=\|P_{U_j}v\|^2,\quad
 A_j=\sqrt d\,(P_{S_j}-P_{U_j})v,\quad z_j=\frac{p_j}{1-p_j}.
\]
Initially all are zero. Vectors such as $A_j$ will also denote their frame coordinates. These are hidden from the algorithm.

\subsection{An exact sequential construction}\label{sec:expose}

At date $j$, include the new query $x\perp U_{j-1}$ in $S_{j-1}$ to form $S^-$ and put $p^-=\|P_{S^-}v\|^2$. If $x$ extends the space, append its normalized external component to the frame. This adds a hidden coordinate to $A_{j-1}$ with law
\begin{equation}\label{eq:external}
        \xi=\sqrt{d(1-p_{j-1})}\,\frac{g_0}{\sqrt{g_0^2+H_0}},
     \qquad g_0\sim\N(0,1),\quad H_0\sim\chi^2_{d-\dim S_{j-1}-1}.
\end{equation}
Rotate the active list in $S^-\ominus U_{j-1}$ to put $x$ first. Call its first coordinate $\beta=\sqrt d\, x^\top v$ and the remaining list $A_0^-$. Thus $r_j-r_{j-1}=\beta^2/d$.

In $\sqrt d\,Yx$ the entries along old queries are already known by symmetry. Record the entry along $x$ divided by $\sqrt2$, the entries in the frame of $A_0^-$, and the residual in $(S^-)^\perp$ of dimension $h=d-\dim S^-$. The first two observations are independent unit-variance normals with respective means
\begin{equation}\label{eq:direct}
          \frac{\lambda\beta^2}{\sqrt{2d}},
             \qquad \frac{\lambda\beta A_0^-}{\sqrt d}.
\end{equation}
For the residual, draw $g\sim\N(0,1)$ and $H\sim\chi^2_{h-1}$, and set
\begin{equation}\label{eq:column}
    b=g+\lambda\beta\sqrt{1-p^-},\qquad
    L=H+b^2,\qquad E_j=\frac{L-h}{\sqrt{2h}} .
\end{equation}
Use a uniform residual direction in this complement. Its length is $\sqrt L$. With the residual direction appended last, the new active list is
\begin{equation}\label{eq:list}
       A_j=\left(A_0^-,\,\sqrt{d(1-p^-)}\,b/\sqrt L\right).
\end{equation}
All fresh draws, including normal noises in~\eqref{eq:direct} and the random residual direction, are independent conditional on the preceding state. Formulas use the current alternative strength, or zero under the null. In particular $p_j<1$ almost surely for the budgets used here.

To justify this construction, first condition on $v$ and on the independent algorithmic coins. In the complement of the past query space the unexposed noise block has the original Gaussian law with denominator $d$. Rotating to a new unit query, exposing its column and leaving the smaller independent block proves this by induction. The already observed coordinates along old queries impose no new restriction. Conditional on the transcript and the hidden projections revealed so far, the remaining direction of $v$ is uniform in the complement of the frame. Indeed this starts true. A new external query gives~\eqref{eq:external} by the normalized Gaussian representation, with uniform remaining direction. The first two observations use only projections already included. In the complement the Gaussian noise has component $g$ along the remaining direction and perpendicular squared norm $H$. Joint rotational invariance there makes the observed direction uniform even given $g,H$. The cosine with the remaining hidden direction is $b/\sqrt L$. Rotations fixing the reply leave the rest uniform, completing the induction. This argument allows conditioning on the past scalar draws as well. No restriction on continuity of a query rule is needed.

We use the following elementary estimates. In all these draws, with probability tending to one, the absolute normal noises are at most $\log d$ and each chi-square differs from its degrees of freedom by at most $\sqrt d\log d$. This follows by Gaussian tails and the chi-square moment generating function with a union bound, also at adaptive dimensions $d-O(\log d)$. We write $O_*(u)$ for a bound $C'(\log d)^{C'}u$ on these events, with fixed constants. When used in a sum over the dates, another logarithmic factor is harmless.

\subsection{A prefix with nearly null observations}\label{sec:prefix}

Choose $K=\lfloor(\log_a d)/8\rfloor$, so $a^K\asymp d^{1/8}$. Generate the observations through $K$ under the null, including all frame choices and independent coins. Along this history build a Gaussian list $D_j$, starting empty. On any extension append a fresh standard normal, rotate as above, remove the first coordinate $\beta_0$ and append $\lambda\beta_0+g$ with another fresh standard normal. Equivalently scale that coordinate by $\lambda$, add $g$ and reorder. All list noises are independent of the null history.

\begin{lemma}\label{lem:prefix}
The alternative can be coupled to this construction with identical observations through $K$ with probability $1-o(1)$. On events of probability tending to one,
\[
       p_j=O_*(a^j/d),\qquad
        \|A_j-D_j\|=\lambda^j O_*(d^{-1/2})\qquad (j\le K).
\]
There is a unit vector $e$ of the final active list determined by the null history and a standard normal $G$ independent of that history such that
\begin{equation}\label{eq:single}
       A_K=\sqrt{\mu_K}\,G e+\lambda^K O_*(d^{-1/32}),\qquad
             \mu_K\le \frac{a^K}{R}.
\end{equation}
For successive residual queries the list has one active coordinate and $\mu_K=\sum_{i=0}^K a^i$.
\end{lemma}

\begin{proof}
For the observation coupling we need a total variation estimate for~\eqref{eq:column}. A centered chi-square of $m$ degrees divided by $\sqrt{2m}$ has total variation distance $O((\log m)^3/\sqrt m)$ from a standard normal. Indeed on $|x|\le\log m$ insert $m+\sqrt{2m}\,x$ in the gamma density, multiply by $\sqrt{2m}$ and apply Stirling's formula. Expanding $\log(1+\sqrt{2/m}\,x)$ through its quadratic term leaves a log density ratio $O((1+|x|^3)/\sqrt m)$. Outside this interval both tails are smaller by the moment generating function bounds. Conditional on $g$ we may therefore compare $E_j$ to a normal with mean $(b^2-1)/\sqrt{2h}$ and variance $(h-1)/h$. Shifting a unit normal vector by $w$ costs at most $\|w\|$ in total variation. Changing the last variance to one costs $O(1/h)$, for instance by the Gaussian relative entropy formula.

On the stated noise events $\|D_j\|\le C'\lambda^j\log d$ by summing the discounted innovations. To detail the growth argument, stop before the next column if $\|A_i\|>\lambda^i\log^2 d$ at some previous date. Up to that date, each external coordinate is $O_*(1)$, $\beta=O_*(\lambda^j)$ and $p^-=O_*(a^j/d)$ by summing the query squares and using the active norm. Then $L/d=1+O_*(d^{-1/2})$ through $K$. The new external coordinate differs from $g_0$ by $O_*(d^{-1/2})$. The appended coordinate in~\eqref{eq:list} differs from $\lambda\beta+g$ by $\lambda^j O_*(d^{-1/2})$. Since the linear part has norm at most $\lambda$, summing after division by $\lambda^j$ gives the asserted errors whenever observation histories agree, and rules out the stopping event there.

At each step draw the external variables and $g$ independently of the past. Couple the observations to the null observations conditionally on these variables by maximal coupling, keeping a common uniform direction. The conditional distance is $O_*((1+a^j)/\sqrt d)$ from~\eqref{eq:direct} and the radial estimate, using the exact central chi-square observation on the null side. On the actual side $H$ can be recovered from $E_j$ and $g$. The null marginal at each step ignores the list noises, which ensures the independence used above. The sum of the bounds up to first disagreement tends to zero. After disagreement the processes can continue separately. The tail bounds apply to the marginal draws, with no need to assume independence after conditioning on agreement.

It remains to show that just one linear combination of the list noises matters. Conditional on the null history write $C_j$ for the covariance of $D_j$. An external coordinate appends an identity block of size one. Rotation is followed by scaling a single axis by $\lambda$ and adding unit variance on it. Thus $\|C_j\|_{\op}\le\sum_{i=0}^j a^i$. The dimension is at most $j$. Let $F(C)$ be the sum of all principal two-by-two minors. It equals the sum of pairwise products of eigenvalues by the characteristic polynomial. Appending an independent unit variance increases it by $\tr C$. Rotation preserves it. Scaling one coordinate multiplies each minor involving that coordinate by $a$ and leaves the others unchanged. Adding the final variance increases it by the trace on the orthogonal complement. Indeed if the remaining block has trace $t$ and squared Frobenius norm $q$, the queried variance is $u$ and the cross column has squared norm $v'$, the sum before scaling is $(t^2-q)/2+ut-v'$. The update replaces $u,v'$ by $au+1,av'$. All minors are nonnegative. Hence
\[
      F(C_j)\le a F(C_{j-1})+O(j a^j),\qquad F(C_K)=O(K^2 a^K).
\]
The second eigenvalue is at most $\sqrt{F(C_K)}$ (take it to be zero for a single entry). All except the largest component together have norm $O_*(a^{K/4})$ with high probability, by a conditional Gaussian tail bound. Take $\mu_K$ to be the top eigenvalue and normalize its coordinate to get $G$. The maximizing unit vector is chosen measurably from the covariance, including at ties. The last added variance guarantees $\mu_K\ge1$. Since $a^{-K/4}=O(d^{-1/32})$, this proves~\eqref{eq:single}. For a single chain the first query appends the initial normal and each step updates its only active coordinate, giving the claimed equality.
\end{proof}
\section{A single observation for detection}\label{sec:testing}

We will use a somewhat longer interval than the bounded testing window. This is needed for the unknown-strength question. In the following lemma assume $b_T\le C\log d$. The approximation concerns observable transcripts. Its intermediate construction uses an unobserved normal, which we then eliminate.

\begin{lemma}[Predictable Gaussian shifts]\label{lem:shift}
For $T\ge K$ use the null prefix of Section~\ref{sec:prefix}. Start a list $c_K=\sqrt{\mu_K}\,e$. At each later date pad by zero on extension, rotate as dictated by the history, and write the result as $(u,c^-)$. Put $c_j=(c^-,\lambda u)$. In place of~\eqref{eq:direct} and the radial statistic $E_j$, use conditionally independent unit-variance normals with shift vector
\begin{equation}\label{eq:shifts}
    G^2 w_j,\qquad
    w_j=\frac1{\sqrt d}\left(
          \lambda u^2/\sqrt2,\ \lambda u c^-,\ a u^2/\sqrt2
                                      \right)
\end{equation}
under the alternative, and zero shifts under the null. Here $G$ is one independent standard normal drawn after the prefix. Fresh normal noises and residual directions are independent given the past and $G$. The coefficients are predictable from the observed history. Use a common default rule if a proposed squared length is negative.

Under each hypothesis this experiment gives the transcript to $o(1)$ total variation error. On every history, at every $K\le t\le T$,
\begin{equation}\label{eq:energy}
                     \sum_{j=K+1}^t\|w_j\|^2\le b_t^2 .
\end{equation}
\end{lemma}

\begin{proof}
First keep the alternative coordinates and observations coupled through $K$ as in Lemma~\ref{lem:prefix}. For the remaining steps, temporarily stop the comparison if the active norm exceeds $\lambda^j\log^3 d$. Until this happens the same bounds on $\beta$ and $p^-$ as in that proof hold, now with $a^j=O(\sqrt d\log d)$. Thus $p^-=O_*(d^{-1/2})$ and $L/d=1+O_*(d^{-1/2})$. Compared with multiplying the queried coordinate by $\lambda$, the update~\eqref{eq:list} adds $O_*(1)$ in norm including the possible extension. On common histories,
\[
   \lambda^{-j}\|A_j-G c_j\|
     \le O_*(d^{-1/32})+O_*(\lambda^{-K})=O_*(d^{-1/32}).
\]
Indeed the errors accrue with factors at most $\lambda$ and the discounted sum of unit innovations is $O(\lambda^{-K})$. Since $\|c_j\|\le\lambda^j/\sqrt R$ and $|G|\le\log d$ with high probability, this also prevents stopping at a common history.

For the observable comparison draw the new external coordinate, if any, and the axial noise $g$ first. The conditional radial mean relative to the unit normal approximation satisfies
\[
   \frac{b^2-1}{\sqrt{2h}}
       =\frac{a\beta^2}{\sqrt{2d}}+
         O_*\left(\frac{1+\lambda^j}{\sqrt d}
                    +\frac{a^{2j}}{d^{3/2}}\right).
\]
This uses $d-h=O(\log d)$ and $p^-=O_*(a^j/d)$. Replacing the actual active coordinates by the retained ones, including zero padding, costs at most $O_*(d^{-1/32} a^j/\sqrt d)$ in the norm of all mean shifts together. The radial normal approximation of Lemma~\ref{lem:prefix} costs another $O_*(d^{-1/2})$. All bounds are summable with sum $o(1)$.

More explicitly, couple the next observations maximally conditional on the two pasts, $G$ and the new scalar draws just described. The ideal marginal depends only on its own history and $G$. The actual one uses the exact kernel of Section~\ref{sec:expose}, and the actual $H$ is reconstructed after the coupling. Keep the residual direction common. A first disagreement requires either a failed prefix, a noise bound failure or a failed observation coupling before stopping. The respective probabilities tend to zero, using the conditional distances summed only on still common histories. Thus discontinuous choices of the next query cause no additional error. Under the null one need only replace centered radial observations by normals. A negative simulated length has negligible probability since $h=d-O(\log d)$ and the radial shifts are nonnegative.

For the energy put $x=\|c_{j-1}\|^2$, $t'=u^2$. Then $x'=\|c_j\|^2=x+(a-1)t'\le ax$ and
\begin{equation}\label{eq:bill}
        d\|w_j\|^2=a t'(x-t')+(a+a^2)(t')^2/2
                         =\frac{(x')^2-x^2}{2R}.
\end{equation}
Summing and using $\mu_K\le a^K/R$ proves~\eqref{eq:energy}.
\end{proof}

\subsection{Simulation without the hidden amplitude}

For a fixed horizon $t$, flatten the observations after the prefix into scalar coordinates. The coefficient $w$ of each is known before observing it. Start with $Z$ from~\eqref{eq:binary} with $b_t$ in place of $b_T$, and a remaining squared budget $r=b_t^2$. Generate the null prefix independently. If $r>0$, draw an independent standard normal $V$, emit the first entry below and save the second as the new $Z$:
\[
 \frac1{\sqrt r}
 \begin{pmatrix} w & \sqrt{r-w^2} \\ \sqrt{r-w^2} & -w \end{pmatrix}
 \begin{pmatrix} Z\\ V\end{pmatrix},\qquad r\leftarrow r-w^2.
\]
The energy bound makes the matrix well defined. Conditional on $G$ and the past, the old $Z$ has variance one and mean $\sqrt r\,G^2$ under the alternative, or zero under the null. Orthogonality gives independent entries conditionally, with exactly the desired emitted and remaining means. This proves the invariant by induction. Once the remaining budget is zero generate pure noise. The construction uses only the input scalar and fresh randomness. It applies equally if an earlier date is the horizon. The prefix and the rule for generating subsequent observations are consistent under restriction to an earlier date, since $K$ is independent of the horizon. If $T<K$, coupling the whole transcript to the null prefix suffices.

\subsection{Attaining the comparison}

Along successive residuals write $D_j=\sqrt{d/2}\,x_{j-1}^\top Y x_{j-1}$ and use $E_j$ of~\eqref{eq:column} with $h=d-j$. Both are observable. For any tuning value $\gamma>1$ set
\begin{equation}\label{eq:stat}
    S_t(\gamma)=\frac{\sum_{j=1}^t\gamma^{2(j-t)}(D_j+\gamma E_j)}
              {\sqrt{(1+\gamma^2)\sum_{j=1}^t\gamma^{4(j-t)}}}.
\end{equation}
Use an arbitrary definition on a zero residual. Through $K$ replace the null radial observations by independent standard normals at vanishing total variation cost. After $K$ the list has a single coordinate. Thus the ideal observations are independent unit normals given $G$, with deterministic coefficient vectors
\[
     w_j=\frac{\lambda a^{j-1}}{R\sqrt{2d}}\,
                    (1-a^{-(K+1)})(1,\lambda)
                 \qquad (j>K)
\]
and zero coefficients in the prefix. Dropping the factor $1-a^{-(K+1)}$ and extending these coefficients to all $j\le t$ changes the vector in Euclidean norm by $O(b_t a^{-K}+b_K)=o(1)$ for $K\le t\le T$. For $t<K$ the same conclusion follows from $b_t\le b_K$. The full vector has norm $b_t\sqrt{1-a^{-2t}}$ by a geometric sum. Replacing that norm by $b_t$ costs $O(d^{-1/2})$. Its unit direction is exactly the weight vector of $S_t(\lambda)$. Conditional normal distances are bounded by the coefficient error times $G^2$, of mean one. Consequently, uniformly for $1\le t\le T$, the marginal test score has the laws~\eqref{eq:binary} with $t$ in place of $T$, up to vanishing total variation. At $t=0$ independent noise suffices.

The likelihood ratio of the scalar experiment is increasing, being a mixture of the increasing functions $\exp(\theta y-\theta^2/2)$ for $\theta=b_T G^2\ge0$. Its level-$\alpha$ power is~\eqref{eq:power} without the error term. A vanishing error in level can be removed by diluting a test with independent nonrejection, losing $o(1)$ at a fixed interior level. This proves the finite-window claim. If $b_T\to\infty$, use the earlier of $T$ and the first date with $b_t\ge\log d$. The coefficient there diverges but is $O(\log d)$, giving consistency. Subsequence selection covers every budget sequence. This proves Theorem~\ref{th:test}.\fin
\section{Testing without a supplied strength}\label{sec:seq}

We prove Theorem~\ref{th:unknown}. The strength used to evaluate the deadline need not be reconstructed from the data. The date itself gives a sufficiently accurate choice of weights.

\subsection{One test for every deadline}

Scan dates $1\le t\le C\log d$ with $C>1/(4\log\lambda_-)$, rounding the upper bound down. Stop at the first $S_t(\gamma_t)>u_d$, where $\gamma_t$ is $d^{1/(4t)}$ clipped to $I$. The null crossing probability $q_d$ tends to zero. Indeed the null observations over all these dates can be coupled to independent standard Gaussian coordinates with error $o(1)$ by the central chi-square estimate. Each normalized score then has a standard normal law and
\[
           C\log d\,\Phi(-u_d)\le C/(\sqrt{2\pi}\,u_d).
\]
Use the exact null crossing probability, a deterministic function of known parameters. When $q_d\le\alpha$ give an immediate alarm with independent probability $(\alpha-q_d)/(1-q_d)$, running the scan otherwise. For any earlier dimensions use only an independent level-$\alpha$ decision. This gives the common null guarantee.

At $t=t_s(\lambda)$ we have $s u_d\le b_t\le a s u_d$, and
\[
 \sup_{\lambda\in I}|\gamma_{t_s(\lambda)}-\lambda|
       =O_{I,s}\big((1+\log u_d)/\log d\big).
\]
This follows directly by taking logs. The unit vector of score weights in~\eqref{eq:stat} is Lipschitz in $\gamma\in I$ uniformly in $t$, since the derivatives of the unnormalized terms, indexed backwards by $k$, are bounded by $C_I(k+1)\lambda_-^{-2k}$ and the norm is at least one. Therefore its inner product with the true weight vector tends uniformly to one. The ideal observation comparison for the chain applies to this projected score too. On $sG^2>1+\eps$ the conditional mean exceeds $(1+\eps/2)u_d$ for large $d$, up to the vanishing approximation error in law. The crossing event includes a crossing at this date in the continued sequence. Letting $\eps$ decrease to zero gives the lower bound after accounting for the immediate alarm. Neither the scan nor the randomization uses $s$.

\subsection{A deadline at which false alarms are scarce}

Let $m=\lceil\log\log d\rceil$. The continuous function
\[
    \lambda\longmapsto
       \frac{\log(s u_d\sqrt{2dR(\lambda)^3})}{2\log\lambda}
\]
has endpoint values separated by a positive constant times $\log d$ to leading order. Thus we can take $n_d\asymp_I(\log d)/m$ integer dates $t_i$ separated by at least $m$, and strengths $\lambda_i\in I$ satisfying $b_{t_i}(\lambda_i)=s u_d$ exactly. Their deadlines are $t_i$. For any one procedure the intervals $(t_i-m,t_i]$ are disjoint. At some index $i$ the probability of the first alarm in that interval under the null is at most $\alpha/n_d$. This index may depend on the procedure.

Here the accuracy of the null comparison matters. An additive $o(1)$ error in this last probability could overwhelm $1/n_d$. In the ideal experiment of Lemma~\ref{lem:shift}, the null prefix is exact and only central radial variables change thereafter. The sum of their total variation errors is $O((\log d)^4/\sqrt d)=o(1/n_d)$. This bound applies also to a padded sequential procedure. The alternative error need only be $o(1)$, uniformly in the chosen strength. Work in the ideal experiment at this index.

Conditional on $G=g$, the simulator at horizon $t_i-m$ uses a normal shift of size $s u_d\,a^{-m}g^2=o(1)$ uniformly for bounded $g$. Hence the conditional probability of an earlier alarm is at most $\alpha+o(1)$. At horizon $t_i$ the simulator uses shift $s u_d g^2$. On $s g^2\le1-\eps$ this shift $\theta$ is at most $(1-\eps)u_d$ for fixed $0<\eps<1$. Split the scalar observation at $z=(1-\eps/2)u_d$. Below $z$ its likelihood ratio $\exp(\theta x-\theta^2/2)$ is at most $\exp(z^2/2)$. Above $z$ the shifted mass is at most $\Phi(-\eps u_d/2)$. The null simulation law is independent of $g$. Thus the conditional probability of an alarm in the selected interval is bounded by
\[
       e^{z^2/2}\frac{\alpha+o(1)}{n_d}+\Phi(-\eps u_d/2)=o(1),
\]
as $e^{z^2/2}=(\log d)^{(1-\eps/2)^2}$. On this set the total probability of an alarm by the deadline is thus at most $\alpha+o(1)$. Elsewhere use one. Integration followed by $\eps\downarrow0$ proves the upper bound.\fin
\section{The estimation transition}\label{sec:estimate}

At the later transition the query space can already contain a positive fraction of the squared projection of $v$. Here the ratio $z_j=p_j/(1-p_j)$ removes the loss from normalizing new replies.

\subsection{An upper bound on the whole observed space}

For $K<T$ and $B_T=O(1)$ set
\[
       f(z)=\frac{az}{1+z},\qquad
       D=z_K-a r_K,\qquad c=z_K+\frac{D}{a-1}=\frac{z_K-r_K}{R}.
\]

\begin{lemma}\label{lem:odds}
Uniformly over adaptive methods,
\[
           z_T\le f^{\,T-K}(c)+o_p(1)
\]
where the exponent denotes iteration. For successive residual queries we have equality up to $o_p(1)$.
\end{lemma}

\begin{proof}
For an external query the increase from $p_{j-1}$ to $p^-$ uses fraction $u=g_0^2/(g_0^2+H_0)$ of the remaining mass. The increase in odds is $(1+z_{j-1})u/(1-u)$. For the reply,~\eqref{eq:column}--\eqref{eq:list} give the exact identity
\begin{equation}\label{eq:odds}
    z_j-\frac{p^-}{1-p^-}
             =\frac{(\lambda\beta+g/\sqrt{1-p^-})^2}{H}.
\end{equation}
Indeed the new fraction of the remaining mass is $b^2/(H+b^2)$.

Work through the first crossing of a large fixed bound $M$ by $z_j$, including that step. Use the noise events of Section~\ref{sec:expose}. Before each reply $1/(1-p^-)$ stays bounded by a constant depending on $M$. Take $\delta=d^{-1/32}$ and $\omega=d^{-1+1/16}$. Summing the increases yields
\begin{equation}\label{eq:acc}
        z_j=z_K+a(r_j-r_K)+O_M(\delta r_j+\omega)
                      \qquad(K<j\le T).
\end{equation}
In fact $H/d=1+O_*(d^{-1/2})$. The cross term in the squared numerator of~\eqref{eq:odds} is bounded in absolute value by $\delta\beta^2+C_M(\log d)^2/\delta$. All terms independent of $\beta$ sum after division by $H$ to $O_M(\omega)$, as do the external increments. The remaining sum uses $\sum_{i=K+1}^j\beta_i^2=d(r_j-r_K)$.

Since $U_j\subseteq S^-$, we have $r_j\le p_{j-1}+O_*(1/d)$. For the successive residuals $U_j=S_{j-1}$ at every such step. Hence
\begin{equation}\label{eq:one}
        z_j\le f(z_{j-1})+D+C_M(\delta z_{j-1}+\omega),
\end{equation}
with a corresponding lower bound using the negative error for the chain.

Here is a comparison that keeps the initial constant even when $D$ is negative. Put $q=D/(a-1)$ and $y_j=z_j+q$. Then $c=y_K\ge0$, $y_j\ge c$ by monotonicity of the spaces, and $|q|=O_*(a^K/d)$ by Lemma~\ref{lem:prefix}. For $z,y=z+q\ge0$,
\[
   |f(z)+aq-f(y)|=a|q|\left(1-\frac1{(1+z)(1+y)}\right)
                   \le a|q|(z+y).
\]
Consequently the upper comparison for $y_j$ is with $f(y_{j-1})$ plus $C_M(\delta y_{j-1}+\omega+\delta|q|)$. The chain has the two-sided comparison with this error.

Let $v_i=f^i(c)$ and $h_i=(y_{K+i}-v_i)_+$, replacing the positive part by absolute value for the chain. The map $f$ is increasing and $a$-Lipschitz on nonnegative arguments. Since $v_i\le a^i c$, we obtain
\[
 h_{i+1}\le (a+C_M\delta)h_i+C_M(\delta a^i c+\omega+\delta |q|).
\]
Starting at $h_0=0$, divide by $a^{i+1}$ and sum with amplification at most $\exp(C_M\delta T)$. This gives
\[
     \max_{i\le T-K} h_i
       \le C'_M T a^{T-K}\big(\delta c+\omega+\delta |q|\big)=o(1)
\]
up to the stop. Indeed $a^T=O(d)$, $a^K\asymp d^{1/8}$ and $c=O_*(a^K/d)$. As $v_i\le a$ for $i\ge1$, choosing $M>a+1$ excludes a crossing on these events. Removing $q=o(1)$ proves the lemma.
\end{proof}

\subsection{From a projection to an estimate}

Write $n=T-K$. Iteration and conversion back to a fraction give
\begin{equation}\label{eq:iter}
       \frac{f^n(c)}{1+f^n(c)}
        =\frac{a^n c}{1+c\sum_{i=0}^n a^i}.
\end{equation}
By Lemma~\ref{lem:prefix},
\[
     c=\frac{\|A_K\|^2}{dR}+O_*(a^{2K}/d^2),\qquad
     a^n c\le B_T G^2/R^2+o_p(1)
\]
with equality to this accuracy for the chain. Since $\sum_{i=0}^n a^i=(a^n-1/a)/R$, the right side of~\eqref{eq:iter} is an increasing function of $a^n c$ up to the vanishing subtraction $c/(aR)$ in its denominator. Thus
\begin{equation}\label{eq:span}
                    p_T\le W_T+o_p(1)
\end{equation}
in the coupling, with equality for the chain. When $T\le K$ the same conclusion follows from the prefix bounds. Any returned direction has squared overlap at most $p_T+o_p(1)$, since conditional on the revealed projections and transcript its component outside $S_T$ has inner product with $v$ of conditional second moment at most $1/(d-2T)$.

For completeness one can read the projection directly from the chain in a bounded estimation window. Write $u_i=x_i^\top v$, $0\le i\le T$. For $i<T$, $x_i^\top Y x_i=\lambda u_i^2+O_*(d^{-1/2})$. From the last residual length use
\begin{equation}\label{eq:read}
      u_T^2=\frac{(L-H)(1-p_{T-1})}{L},\qquad
      p_{T-1}=\sum_{i=0}^{T-1}u_i^2 .
\end{equation}
Estimate $u_i^2$ for $i<T$ by the observed diagonal divided by $\lambda$, clipped to $[0,1]$. In~\eqref{eq:read} replace $H$ by $d$ and $p_{T-1}$ by the clipped sum of these estimates, again clipping the output. Since $L\ge H$, each squared magnitude error is $O_*(d^{-1/2})$. Take the nonnegative square roots as coefficients on $x_i$ and normalize, with an arbitrary unit default at zero.

To justify the signs, consider a subsequence $B_T\to B\in(0,\infty)$. For each fixed $l$, the proof of~\eqref{eq:span} at $T-l$ gives the same $G$ with $B_T$ replaced by $B_T a^{-l}$. These limiting captured fractions decrease strictly in $l$ almost surely and tend to zero. Consequently each fixed number of last coordinates has squared magnitudes converging jointly in law to strictly positive differences. The coordinates have a common sign with high probability by~\eqref{eq:column}--\eqref{eq:list}, since $1-p_{T-1}$ is bounded away from zero with high probability. The total earlier squared magnitude is arbitrarily small in probability on taking the number retained large. Also the sum of squared errors in the estimated absolute values is at most the sum of errors in the squares in absolute value, hence $o_p(1)$. The reconstructed vector before normalization is therefore within $o_p(1)$ of $P_{S_T}v$ up to sign. Its squared overlap after normalization is $p_T+o_p(1)$ since the limiting projection is nonzero almost surely. When $B_T\to0$ the upper bound already suffices.

\subsection{The leading eigenline and longer runs}

Let $\theta_1>\theta_2\ge\cdots$ be the eigenvalues of $Y$ with eigenvectors $e_i$ and write $v_i=e_i^\top v$ here. We use the classical full-matrix limits $\theta_1\to\lambda+1/\lambda$, $\theta_2\to2$, $v_1^2\to R$ in probability. To fix the normalization, the noise in~\eqref{eq:model} has limiting semicircle law on $[-2,2]$ and extreme eigenvalues tending to the two endpoints \citep[equations (5)--(8)]{zhang}. In \citet[Theorems 2.1--2.2]{bgn} use the transform $m(x)=(x-\sqrt{x^2-4})/2$ at $x>2$. Orthogonal invariance and independence apply here. The outlier satisfies $m(x)=1/\lambda$, giving $x=\lambda+1/\lambda$, and $-1/(\lambda^2 m'(x))=R$. Interlacing gives the second eigenvalue limit. For every unit vector $q$ based even on all of $Y$ and independent coins,
\begin{equation}\label{eq:eigen}
       |q^\top v|^2=R\,|q^\top e_1|^2+o_p(1).
\end{equation}
In fact the posterior density relative to the uniform measure is proportional to $\exp(d\lambda v^\top Yv/2)$. Conditional cross moments vanish by sign symmetry. For $i>1$ rotate coordinates $1,i$ in the integral of $v_1 v_i$ times this density. Differentiation on the compact sphere with derivatives $v_1'=v_i$, $v_i'=-v_1$ gives
\[
 d\lambda(\theta_1-\theta_i)\E[v_1^2v_i^2\mid Y]
           =\E[v_1^2-v_i^2\mid Y]\le1.
\]
On a fixed positive gap event this bounds every $\E[v_i^2\mid Y]$ by $O(1/d)+\PP(v_1^2<R/2\mid Y)$, splitting at $R/2$. The bound tends to zero in mean including the exceptional gap event. This proves~\eqref{eq:eigen} by conditional second moments.

For $B_T\to\infty$ this supplies the upper bound $R+o_p(1)$. For attainment, stop at the first date with $B_t\ge L_0$ for any fixed $L_0>0$. The overshoot factor is at most $a$. First let $d$ and then $L_0$ tend to infinity, or choose a diagonal sequence of such rules. Together with the continuous positive-threshold laws at $0<B<\infty$ and boundedness of squared overlaps this proves the tail and mean claims in Theorem~\ref{th:estimate}.

There is also a convenient polynomial readout. Let $P_0(x)=1$, $P_1(x)=x$, $P_{j+1}(x)=xP_j(x)-P_{j-1}(x)$. Normalize
\begin{equation}\label{eq:filter}
           \sum_{j=0}^T P_j(\lambda+1/\lambda)\, P_j(Y)x_0 .
\end{equation}
The successive products determine this vector in the Lanczos basis, including the coefficient along $x_T$. For $T=O(\log d)$, \citet[Theorem 1, equations (22)--(24)]{zhang} gives its mean squared overlap with the leading eigenline as $\E[D G^2/(1+D G^2)]+o(1)$, with $D=\sum_{j=0}^T P_j(\lambda+1/\lambda)^2/d$. Normalizing the independent Gaussian start has no effect. Since $P_j(\lambda+1/\lambda)=\lambda^j(1-a^{-j-1})/R$, $D\sim B_T/R^3$ when $T\to\infty$. Thus the mean reaches the upper bound. In the coupling of~\eqref{eq:span} the positive excess over $W_T$ has vanishing expectation by boundedness, so the mean equality forces the absolute error to vanish in mean as well. This transfers the entire law to~\eqref{eq:filter} at bounded $B_T$. At larger budgets one can cap $T$ at $\lceil\log_\lambda d\rceil$ and use the full-data upper bound. The direct readout above proves the optimality theorem independently of this polynomial result.\fin
\section{Keeping the evidence from earlier products}\label{sec:empirical}

Even for known strength there is a reason to keep earlier scores. Once a chain has accumulated most of the information about the spike, its newest orthogonal directions can have very little left to reveal. One can see the effect in the left panel of Figure~\ref{fig:power}.

Cap the number of products at $\lceil\log^2 d\rceil$, writing $T$ for this capped budget. For $T>0$ use the null quantile of
\begin{equation}\label{eq:guard}
       \max\left\{S_T(\lambda),\ \max_{1\le j<T}S_j(\lambda)-\sqrt{\log d}\right\}
\end{equation}
with the inner maximum empty at $T=1$. This attains Theorem~\ref{th:test} for every budget sequence. Under the null the normal approximation to all the radial coordinates still has vanishing total error over $\lceil\log^2 d\rceil$ dates. A Gaussian union bound shows that the penalized earlier terms exceed any fixed threshold with vanishing probability. Thus the null quantile tends to the ordinary normal cutoff. The final score suffices for bounded $b_T$. If $b_T$ diverges, consider the earlier of $T$ and the first date with $b_t\ge\log d$. The score there has the scalar law up to vanishing total variation by Section~\ref{sec:testing}. If $t=T$ no penalty is paid. If $t<T$ the shift is at least $(\log d)G^2$ in the comparison experiment, which clears the penalty with probability tending to one.

\lead{Numerical check.}
We sampled the conditional Gaussian and chi-square draws in Section~\ref{sec:expose} for a single chain at $\lambda=\sqrt2$. For the null we generated observations at strength zero and retained the alternative test weights. The diagonal entries of the tridiagonal matrix are $D_j\sqrt{2/d}$ and the off-diagonal entries are $\sqrt{L/d}$. They determine~\eqref{eq:filter} by its recurrence from the first coordinate. The successive hidden coordinates evaluate the overlap. This simulation avoids storing a dense matrix and makes no claim about the stability of floating point Lanczos orthogonalization.

For dimensions $2^{12}$ and $2^{24}$ we used 30,000 independent runs per hypothesis, through 18 and 30 products respectively. Within a run the decisions at different dates use the same observations. We used the limiting normal cutoff at level $0.05$. The false positive frequencies for~\eqref{eq:guard} ranged from $0.0470$ to $0.0524$, with each individual binomial standard error below $0.003$. At dimension 4,096 the power of the last score alone was $0.929$ at 13 products and $0.533$ at 18. At 18 the guarded statistic gave $0.989$. These finite-sample examples concern known strength. They provide no evidence about the optimality of a procedure against adaptive competitors.
\section{Scope and verification}\label{sec:scope}

The results concern one real symmetric Gaussian matrix with exact products. The strength stays a fixed distance above one. At the spectral transition the estimates based on a geometric series are no longer uniform. Other open directions include simultaneous inference on the number and the strengths of several spikes.

The companion for this paper is \href{https://github.com/joshnunley/adaptive-spike-queries/tree/v2.0.0}{\texttt{adaptive-spike-queries}, version 2.0.0}. It proves Theorems~\ref{th:test}--\ref{th:unknown} in Lean, from the matrix model to the final statements. The proofs use only Lean's three standard axioms and assume no result of another paper. Its guide names the Lean statement behind each claim, and one command replays all checks. The companion also contains the simulation and figure programs. No simulated value is used as a mathematical premise.

Theorem~\ref{th:test} is proved uniformly over all horizons and over strengths in a compact interval above one, with the simulation of transcripts in both directions. Theorem~\ref{th:estimate} is proved for the spike and for the leading eigenline, uniformly over all horizons. The proof for the eigenline derives what it needs about the spectrum, including the separation of the leading eigenvalue, and does not use the cited limits. The proof of Theorem~\ref{th:unknown} includes the expansion of the deadlines and its two consequences.

In a few places Lean takes another route to the same statement. The test statistics use a function of each residual length that is exactly normal under the null in place of $E_j$, and leave out the first dates. Their null laws are then exactly normal. Theorem~\ref{th:estimate} is attained by normalizing $\sum_{j\le T}\lambda^jP_j(Y)x_0$, with $T$ capped at the largest $n$ satisfying $a^n\le d^{1+1/400}$. The Lanczos products determine this vector. With the same cap, Lean proves that the polynomial readout~\eqref{eq:filter} attains every claim of Theorem~\ref{th:estimate}, without the mean formula cited there. The direct readout based on~\eqref{eq:read}, the guarded statistic~\eqref{eq:guard} and the comparisons with the literature rest on the written arguments.

\lead{Authorship and AI use.}
Joshua Nunley directed this work. OpenAI Codex (GPT-6) contributed extensively to developing the mathematical results, writing and revising the proofs and manuscript, implementing the programs and the first Lean proofs and checking the results. Claude (Anthropic) formalized Theorems~\ref{th:test}--\ref{th:unknown} and the polynomial readout in Lean (91 of 106 modules), working from the written proofs by Codex, which also wrote the remaining modules. Model reviews are distinct from human checking.

\end{document}